\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=23mm,bottom=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}\newtheorem{example}{Example}
\newcommand{\pr}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\pref}{\operatorname{Pref}}
\newcommand{\sig}{\{0,1\}}
\newcommand{\cyl}[1]{[#1]}
\newcommand{\blank}{\square}

\title{\vspace{-2em}Random Turing machines on scattered\\ context-free input languages}
\author{Vasiliy Gapanenok}
\date{\vspace{-3em}}
\begin{document}
\maketitle
\begin{abstract}
We prove that a uniformly random labelled $N$-state Turing machine
with a one-way infinite tape and a nonaccepting crash at the left
edge accepts no word of a fixed binary context-free language $K$
with probability tending to one as $N\to\infty$ if and only if $K$
is lexicographically scattered. Otherwise, with probability bounded
away from zero, the machine accepts an entire prefix cylinder whose
intersection with $K$ is non-scattered.
\end{abstract}

\section{The input language as a parameter}
Hamkins and Miasnikov~\cite[Corollary 6 and the discussion following it]{HM}
obtained generic finiteness of the domain under a unary input convention.
We ask which restrictions on the input words lead to simultaneous
avoidance by one random machine. The left edge is essential to our
argument. Our alphabet and halting conventions are specified below.

Fix $\Sigma=\sig$, ordered by $0<1$, and a finite tape alphabet $\Gamma$
containing $\Sigma$ and a separate blank $\blank$. For $N\ge1$ put
$Q=\{1,\ldots,N\}$. Choose a table uniformly from all functions
\[
 Q\times\Gamma\longrightarrow
 (Q\sqcup\{A,R\})\times\Gamma\times\{-1,+1\}.
\]
All entries are independent. The initial state is 1. Cells are numbered
from zero, with the head initially at zero. The input starts there and is
padded to the right by blanks. Targets $A,R$ halt immediately with
acceptance or rejection. For a working target the machine writes the
specified symbol and moves one cell. A move left from zero crashes without
accepting. An infinite run does not accept. Write $M_N$ for the machine
and $J_N=K\cap L(M_N)$, using the same table on every input.

Write $\cyl p=p\Sigma^*$ and let $\partial K$ consist of infinite binary
sequences all of whose finite prefixes belong to $\pref(K)$, the tree
of prefixes of words in $K$. A language is \emph{scattered} if its
lexicographic order, with a proper prefix preceding its extensions,
contains no copy of $(\mathbb Q,<)$.

\begin{theorem}\label{main}
For context-free $K\subseteq\Sigma^*$ the following are equivalent.
\renewcommand{\labelenumi}{(\roman{enumi})}\begin{enumerate}\setlength{\itemsep}{0pt}
\item $K$ is scattered.
\item $\partial K$ is at most countable.
\item $\pr(J_N=\varnothing)\to1$.
\item $\pr(J_N\text{ is finite})\to1$.
\item $\pr(J_N\text{ is scattered})\to1$.
\end{enumerate}
If $K$ is non-scattered, then
\[
 \liminf_{N\to\infty}\pr\bigl(\exists p\in\Sigma^*:
 \cyl p\subseteq L(M_N),\ K\cap\cyl p\text{ is non-scattered}\bigr)>0.
\]
In particular, $\liminf_N\pr(J_N\text{ is non-scattered})>0$.
\end{theorem}

\newpage
\section{From order to branching}
\paragraph{The boundary criterion.}
By \'Esik's Proposition~2.1~\cite{E}, $K$ is non-scattered exactly
when its prefix tree contains an embedded full binary tree. Equivalently,
some nonempty set $S\subseteq\pref(K)$ has the following property.
For every $p\in S$ there is an extension $t$ of $p$ such that both
$t0$ and $t1$ have extensions in $S$. Choosing these descendants
recursively gives the embedding. Its image conversely supplies such a set.

Given $S$, any proposed enumeration of paths misses a path.
At stage $i$, extend the current vertex to a descendant in $S$ that
disagrees with path $i$ at the split. The increasing union is a path.
Conversely, if $\partial K$ is uncountable, let $S$ consist of prefixes
carrying uncountably many paths. Discard all paths through prefixes
outside $S$. Only countably many paths are discarded, since there are
countably many finite words. Above each $p\in S$ choose two remaining
paths. Their first disagreement gives the required split.
This proves (i) $\Leftrightarrow$ (ii) for arbitrary binary languages.

\paragraph{Two return words.}
Suppose now that $K$ is context-free and non-scattered.
Delete $\varepsilon$ if present. An embedded copy of $\mathbb Q$
cannot use the least word, so $K'=K\setminus\{\varepsilon\}$ is still
non-scattered and in particular nonempty. Use standard grammar
normalization as in~\cite[opening of Section~3]{E} to obtain a grammar
for $K'$ without useless nonterminals, empty productions or left recursion.
Preserving the actual words of $K'$ matters here.

By~\cite[Theorem~3.1, conditions 1 and 2]{E}, there are a nonterminal
$X$, prefix-incomparable terminal words $a,b$ and sentential forms
$P,Q$ with
\[
 X\Rightarrow^* aXP,\qquad X\Rightarrow^* bXQ.
\]
Accessibility and productivity give a derivation from the start symbol
to $yXR$ with $y$ terminal. For any $w\in\{a,b\}^*$, iterate the returns
at the displayed occurrence of $X$ to reach $ywXR_w$. Complete the suffix
to terminals. Thus $y\{a,b\}^*\subseteq\pref(K')\subseteq\pref(K)$.

Write $a=s0u'$, $b=s1v'$ after
interchanging the blocks if necessary. With $x=ys$, $u=0u's$ and $v=1v's$,
\[
 x\{u,v\}^*=y\{a,b\}^*s\subseteq\pref(K).
 \tag{1}
\]
The final inclusion follows by appending one more block before taking
a prefix. Call a word $p$ \emph{full} if $p\{u,v\}^*\subseteq\pref(K)$.
Both $pu$ and $pv$ are then full. For every full $p$, the prefix tree of
$K\cap\cyl p$ contains the same branching below $p$, so this intersection
is non-scattered.

\begin{example}[Exponential growth with a single path]
The grammar $S\to 0S0\mid 0S1\mid\varepsilon$ generates
$K=\{0^jw:j\ge0,\ w\in\Sigma^j\}$. There are $2^j$ words of length $2j$.
Yet a prefix whose first $1$ follows $k$ zeros can extend only to words
of length at most $2k$, since $j\le k$. Thus $\partial K=\{0^\omega\}$
and Theorem~\ref{main} gives $\pr(J_N=\varnothing)\to1$.
Compare $D=(00\mid 01)^*$. Both languages have exactly the same number
of words at every length, including zero words at odd lengths.
Yet $\partial D$ is uncountable, since the second bit of each pair
is arbitrary. Thus for $D$ the probability of avoidance stays bounded
away from one. The counting function alone cannot distinguish the two
regimes.
\end{example}

\newpage
\section{Simultaneous crashes and acceptance marks}
\begin{lemma}\label{small}
For any $K$ with countable boundary and every $\epsilon>0$ there is a
finite $t$ such that, for all sufficiently large $N$, with probability
at least $1-\epsilon$ every run on $K$ crashes by time $t$.
\end{lemma}
\begin{proof}
For a fixed initial tape, expose entries only when needed. Conditional
on a finite history of distinct queries, all unqueried entries retain
their uniform product law, since that history fixes just the answers
already exposed. Until a terminal or repeated state occurs, head motion
therefore agrees with a simple symmetric walk. At step $j$ the chance
of such an exception is at most $(j+2)/(N+2)$, conditional on reaching
the step without an exception. For fixed $t$ the cumulative loss is
$O(t^2/N)$. The probability that the walk hits $-1$ by time $t$ tends
to one, by recurrence.

The closure of the padded inputs in the compact product $\Gamma^{\mathbb N}$
is the union of the padded inputs and the encoded paths in $\partial K$.
Indeed, a blank fixes the finite input through its first blank. In the
absence of blanks every finite prefix must extend to a word of $K$.
Thus the closure is countable. The empty case is immediate. Otherwise
enumerate it as $(x_i)_{i\ge0}$, allowing repetitions. For each $i$
choose $t_i$ so that eventually the probability of failing to crash by
$t_i$ on $x_i$ is at most $\epsilon 2^{-i-1}$.
The first $t_i$ symbols determine the first $t_i$ steps up to halting.
The corresponding open cylinders cover the closure. Take a finite
subcover, use the largest selected time and sum the selected error
bounds. No independence between inputs is required.
\end{proof}

\paragraph{Acceptance marks.}
First generate a base table $B$ with uniform targets in $Q\sqcup\{R\}$.
Independently mark each entry with probability $1/(N+2)$ and replace
each marked target by $A$. This gives exactly the required table, since
each other target has probability $\frac{N+1}{N+2}\frac1{N+1}$.
Let $D(B)$ be the number of distinct entries used by $B$ on at least
one input from $K$. A run agrees with its base run up to the first mark.
Consequently
\[
 \pr(J_N=\varnothing)=\E\left[(1-1/(N+2))^{D(B)}\right].
 \tag{2}
\]
Call a base entry \emph{good} if every word in some $\cyl p$ uses that
entry and $K\cap\cyl p$ is non-scattered. Let $G(B)$ count good entries.

\newpage
\section{Exploration of a binary subtree}
\begin{lemma}\label{big}
If (1) holds, there exist $d,c>0$ such that
$\pr(G(B)\ge d(N+2))\ge c$ for all sufficiently large $N$.
\end{lemma}
\begin{proof}
Choose an integer $H\ge1$ so that a symmetric walk on the integers,
started at zero, hits each prescribed level $|u|$ or $|v|$ by time $H$
with probability at least $3/4$. This follows from recurrence by
reflection and translation. Choose a full $z=xu^j$ with $|z|\ge H$. Put
\[
 \eta=\frac1{5(H+1)},\qquad r=1-\eta,\qquad
 d=\frac{\eta}{2(H+1)},\qquad m=\lceil d(N+2)\rceil .
\]
Reserve the initial state. At each query retain a working target only
if it is unreserved, and then reserve it permanently. A target $R$
or a collision ends that attempt. We use at most $|z|+mH$
queries. Even after unsuccessful attempts the conditional probability of
a fresh working target at any new entry is at least
\[
 \frac{N-(1+|z|+mH)}{N+1}\ge r
\]
for large $N$, since $dH<\eta$. This bound also holds conditional on
the direction and symbol written at that query.

Launch by reading $z$ with fresh rightward steps, an event of probability
at least $(r/2)^{|z|}$. On success the head is at the first unread cell.
At a full prefix $p$ so reached, create two tasks, one for each block
$w\in\{u,v\}$. A task starts from the saved configuration after $p$,
with $w$ supplied in the next cells. Follow the run until the first visit
to position $|pw|$, aborting on a failed freshness test or a timeout
after $H$ transitions. Success creates the two tasks at $pw$.

The tasks use separate copies of the tape and share the table. Before
the first visit to $|pw|$ the computation is identical for every
extension of $pw$, since every inspected cell lies below $|pw|$.
A successful task leaves the suffix untouched. The left edge cannot be
crossed in $H$ steps from $|p|\ge H$.

\newpage
The two initial keys at each new vertex differ in their input symbol.
Their state is new, and no other task can enter it as a fresh target.
Within a task, all subsequent queries use newly reserved states.
Thus pending initial keys remain unqueried and distinct. Even a failed
task contributes its initial key to $G(B)$, witnessed by $\cyl{pw}$,
since $pw$ is full. Reserving encountered states on failure is crucial
for the conditional estimates.

Conditionally on the entire history, the success probability of each task
is at least $r^H(3/4)\ge3/5$, by Bernoulli's inequality.
Indeed, for each first-passage direction sequence of length $j\le H$
the probability of following it with fresh targets is at least
$2^{-j}r^j$. Sum over these disjoint sequences.

Start with two pending tasks and process at most $m$ of them. A success
changes queue size $q$ to $q+1$ and a failure to $q-1$. Freeze an empty
queue at zero. For $V(q)=(2/3)^q$ and $q>0$,
\[
 \tfrac35 V(q+1)+\tfrac25 V(q-1)=V(q).
\]
Since $V$ decreases, the conditional expected potential cannot increase.
After $m$ trials the chance of an empty queue is at most $V(2)=4/9$.
A nonempty queue then certifies $m$ distinct good entries. This proves
the lemma with $c=(5/9)(r/2)^{|z|}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Lemma~\ref{small} gives (ii) $\Rightarrow$ (iii), and
(iii) $\Rightarrow$ (iv) $\Rightarrow$ (v) is immediate.
If (i) fails, the structural argument gives (1). Marking any good entry
makes its entire witnessing cylinder accepted, possibly by an earlier
mark. Conditional on $G(B)=g$, the probability of such a mark is
\[
 1-(1-1/(N+2))^g\ \ge\ \frac{g}{N+2+g},
\]
by Bernoulli's inequality applied to the reciprocal. Lemma~\ref{big}
therefore gives probability at least $cd/(1+d)$ of the cylinder event
in Theorem~\ref{main} for all sufficiently large $N$. On that event
$J_N$ contains the non-scattered set $K\cap\cyl p$, excluding (v).
\end{proof}

\paragraph{A sharper bound for the cylinder event.}
Keep $H,z$ fixed. During the launch only $|z|$ queries are needed,
so its probability tends to $2^{-|z|}$. In the queue argument take
$d'=1/(15H^2)$ and $r'=1-1/(10H)$. Since $d'H<1-r'$ and
$(r')^H\ge9/10$, the same freshness and potential estimates apply
with $m'=\lceil d'(N+2)\rceil$. Given at least $m'$ good entries,
the probability of marking one is at least $1-\exp(-d')$.
Thus the lower limit for accepting a cylinder meeting $K$ in a
non-scattered set is at least
$\frac59\,2^{-|z|}(1-\exp(-1/(15H^2)))$.

\newpage
\section{Consequences and verification}
For regular $K$, avoidance is equivalent to polynomial growth. Trim a deterministic automaton to accessible and coaccessible states.
A strongly connected component with two internal transitions
out of one state gives two return blocks with different first letters,
hence (1) and exponential growth (concatenate the blocks in opposite
orders for equal lengths). Otherwise every cyclic component is a simple
cycle, so a finite union of bounded expressions describes $K$.
There are only polynomially many words at each length and countably many
infinite paths, since each eventually stays on a cycle. See also~\cite{KRS}.
Example~1 shows why this growth criterion fails for context-free languages.

The theorem also gives an exponential-time decision procedure for the three asymptotic
questions from a context-free grammar via the scatteredness test
of~\cite{E}. For a DFA the component test above takes polynomial time. For unary inputs the boundary has at most one element.
For two or more input symbols one may restrict to two letters and use
Lemma~\ref{big} with one-letter blocks to obtain a positive lower bound
for the probability of an infinite accepted language.

\paragraph{Formal verification.}
The accompanying Lean 4 development uses Mathlib v4.37.1.
The statement \texttt{Scattered.TM.characterize} takes a binary language
with Mathlib's \texttt{Language.IsContextFree} predicate and the explicit
hypothesis \texttt{OrderFacts}. Its three fields are Proposition~2.1
in the recursive embedding formulation, grammar normalization for the
nonempty language $K\setminus\{\varepsilon\}$, and the equivalence of
conditions 1 and 2 in Theorem~3.1 of~\cite{E} for normalized grammars.
These are the only external mathematical inputs.

Lean derives the boundary criterion, the binary-subtree implication
and the return-word construction from these inputs. It checks the block
rotation, walk recurrence, Lemmas~\ref{small} and~\ref{big}, and
Theorem~\ref{main}, including its cylinder conclusion. The latter is
also available separately as \texttt{Scattered.TM.contextFree\_cylinder}.
The proof of Lemma~\ref{big} is \texttt{hExplore}.

The Lean parameter $n$ counts $N-1$ so that the initial state always
exists. The formal proof averages over finite tables. It proves the
queue bound by induction on the remaining budget with lower bound
$1-V(q)$ and uses recurrence to choose the block horizon.
The formal conclusion gives an eventual positive lower bound, equivalent
to positivity of the lower limit. No convergence in the non-scattered
case is asserted. The sharper exponential constant, Example~1, the applications in this section and
the three external inputs are outside the formal claim.

\paragraph{AI disclosure.}
OpenAI ChatGPT was used to develop the arguments, search the literature, write and test Lean proofs, and draft the manuscript. Codex ran Lean and pdfLaTeX and checked the theorem interfaces. The Lean checks apply to
the stated formal results under the indicated assumptions.

\end{document}